\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\else
  \usepackage{fontspec,unicode-math}
\fi
\usepackage{graphicx,microtype,xcolor,tikz}
\usepackage[font=small,labelfont=bf,justification=raggedright,singlelinecheck=false]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Directional rank and selective hole probabilities in a spherical Fermi gas},pdfauthor={Mark Gladden}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\id}{\mathbf 1}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\HS}{\mathrm{HS}}
\title{Directional rank and selective hole probabilities\\in a spherical Fermi gas}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{19 November 2026}
\begin{document}
\setlength{\textfloatsep}{10pt plus 2pt minus 2pt}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\twocolumn[\maketitle
\begin{abstract}
Can three empty readings in a Fermi gas distinguish analyzer settings that agree on every single and paired hole probability? We consider a zero-temperature ideal gas with a spherical Fermi sea of radius proportional to $R$ in dimension $d\ge2$. Each of finitely many separated open spatial probes vetoes one fixed internal direction. We prove that the logarithmic cost of the joint void in excess of the single costs is of order $R^{d+1}$ precisely when a straight line meets probes whose directions are linearly dependent. If every line meets only independent directions, the excess is $O(R^d\log R)$. For three analyzers with fixed pair-overlap magnitudes $1/2$, changing a cyclic phase leaves every lower-order void probability exactly unchanged at each $R$. When a line meets all three interiors, the triple log probabilities can nevertheless differ by order $R^{d+1}$. The positive bound uses order $R^d$ shared exterior Fourier modes whose relative mismatch is exponentially small. The converse follows by resolving the exterior into tangent half-spaces and controlling mass in a thin spherical collar.
\end{abstract}
\vspace{1em}]
\section{Introduction}
A spherical hole in a zero-temperature ideal Fermi gas has a known large-deviation cost proportional to $R^{d+1}$, with an explicit single-hole coefficient in the homogeneous bulk~\cite{gouraud}. The joint void relative to the product of its marginals isolates the excess cost of emptying several probes together. In one dimension Widom obtained the leading multi-interval sine-kernel asymptotics~\cite{widom}. Fahs and Krasovsky gave the multiplicative constant and a gap-merging transition for two intervals~\cite{fahs}. In higher dimensions we ask when geometry and internal measurements produce an excess on the full single-hole scale.

We consider probes whose empty reading means that a single specified internal mode is empty. Within one fixed gas we can rotate these analyzers while keeping all pairwise overlap magnitudes fixed. In few-photon interference, Menssen et al. already varied the triad phase while fixing all pair moduli, changing triple but not pair coincidences~\cite[Eqs.~(4)--(5) and Fig.~4]{menssen}. Shchesnovich and Bezerra related this Bargmann phase to permutation cycles in multiports, including the fermionic sign~\cite[Sec.~II]{shches}. Related uses of internal overlap Grams and directional sections concern entanglement~\cite{paul,swingle}. The issue here is different: for a hard void in a continuum gas, line geometry determines whether a dependence produces a volume-order family of exponentially small exterior defects and hence a full $R^{d+1}$ excess.

For comparison, the finite-temperature scalar spherical crossover at fixed $2RT/k_F$ has its own explicit action~\cite{thermal}. The measurement considered here has sharp occupation throughout.

The geometry enters through the lines meeting the open probes. If the directions visible on one line admit a dependence, an entire family of exterior waves can use it simultaneously. If the directions visible on every line are independent, averaging over exterior half-spaces bounds the energy lost in any attempted cancellation. The sphere supplies a supporting cap in every direction for the first argument and a specific relation between tangent half-spaces and exterior distance for the second.

\section{Observation and main results}\label{sec:model}
Let $d\ge2$ and $A=B_a(0)\subset\R^d$, $a>0$. Fix $m<\infty$ bounded nonempty open regions $\Omega_i\subset\R^d$, with pairwise positive separation and null boundaries, and unit tags $u_i\in\C^k$ with $k<\infty$. All geometric parameters, $m$ and $k$ are fixed as $R\to\infty$. The gas is in the gauge-invariant quasi-free state with covariance $P_{-RA}\otimes I_k$, where $P_{-RA}$ projects onto momenta in $-RA$. Probe $i$ counts occupation in $L^2(\Omega_i)\otimes\operatorname{span}(u_i)$. The probe subspaces are orthogonal by disjointness of their spatial supports. The disjoint supports make the occupation projections simultaneous even when tags are nonorthogonal. A particle in a locally orthogonal internal mode is permitted.

For $S\subset\{1,\ldots,m\}$ let $H_S$ be the probability that every probe in $S$ reads empty, and write $H_i=H_{\{i\}}$. Set
\begin{equation}
 F_S=\log\frac{\prod_{i\in S}H_i}{H_S},\qquad
 I(\ell)=\{i:\ell\cap\Omega_i\ne\varnothing\}.
 \label{eq:F}
\end{equation}
Larger $F_S$ means a smaller probability relative to the product. We use $X_R\asymp Y_R$ for two-sided bounds with positive constants independent of $R$ for large $R$. An open transversal meets every indicated interior. Contact with a boundary contributes no index to $I(\ell)$.

\begin{theorem}[Directional rank]\label{th:main}
For fixed tags and $F=F_{\{1,\ldots,m\}}$, the following alternatives exhaust the possibilities.
\begin{enumerate}
\item If some affine line $\ell$ meets probes for which $(u_i)_{i\in I(\ell)}$ is linearly dependent, then $F\asymp R^{d+1}$.
\item If $(u_i)_{i\in I(\ell)}$ is linearly independent for every $\ell$, then $0\le F\le C R^d\log R$.
\end{enumerate}
\end{theorem}
The constants may depend on the fixed configuration. No limit for $F/R^{d+1}$ is asserted. If the full family of tags is independent, the stronger upper bound $O(R^d)$ holds in any bounded aperture by the spectral estimate below. A globally singular family can also fall in the second case of Theorem~\ref{th:main}.

For the three-probe experiment take $k=3$ and choose tags realizing
\begin{equation}
 G(\theta)=
 \begin{pmatrix}
 1&1/2&e^{-i\theta}/2\\
 1/2&1&1/2\\
 e^{i\theta}/2&1/2&1
 \end{pmatrix}.\label{eq:Gtheta}
\end{equation}
All principal minors are nonnegative and $\det G=(1+\cos\theta)/4$, so its positive square root supplies tags at every phase in the same internal space. The phase of $g_{12}g_{23}g_{31}$ is the three-ray Bargmann phase; it survives individual rephasing. Define the signed irreducible term
\begin{equation}
 J_3=F_{123}-F_{12}-F_{23}-F_{31}.
\end{equation}
We make no general sign claim for $J_3$.

\begin{corollary}[A tunable triple void]\label{cor:triad}
Every $H_i$ and $H_{ij}$ for \eqref{eq:Gtheta} is independent of $\theta$ at every $R$. If a line meets all three interiors, then, with $\lambda=\lambda_{\min}(G(\theta))$ and $\log(1/0)=+\infty$,
\begin{equation}
 F_{123}(\theta)\asymp
 R^d\bigl[1+\min\{R,\log(1/\lambda)\}\bigr]
 \label{eq:uniform}
\end{equation}
uniformly in $\theta$. Thus $F_{123}(\pi)$ and $J_3(\pi)$ are of order $R^{d+1}$, whereas $F_{123}(0)$ is of order $R^d$ and $|J_3(0)|=O(R^d)$. In particular,
\begin{equation}
 \log [H_{123}(0)/H_{123}(\pi)]\asymp R^{d+1}.
\end{equation}
Without a common open transversal, $F_{123}(\theta)=O(R^d\log R)$ uniformly in $\theta$.
\end{corollary}
The endpoint spectra of $G$ are $(1/2,1/2,2)$ at $0$ and $(0,3/2,3/2)$ at $\pi$. Near $\pi$, $\det G\sim(\pi-\theta)^2/8$ and the other two eigenvalues tend to $3/2$, giving $\lambda\sim(\pi-\theta)^2/18$. When a line meets all three interiors, setting $|\pi-\theta_R|=\exp(-R^\alpha)$, $0<\alpha<1$, gives $F_{123}(\theta_R),J_3(\theta_R)\asymp R^{d+\alpha}$. At each $R$, the single and pair hole probabilities are independent of $\theta_R$. To retain a positive order-$R^{d+1}$ lower bound throughout a phase sequence, the smallest Gram eigenvalue must be exponentially small in $R$ (or zero).

\begin{figure}[tb]
\centering\begin{tikzpicture}[x=.405cm,y=.405cm]
\foreach \dx/\rad in {0/1.05,8/1.35} {
 \begin{scope}[shift={(\dx,0)}]
 \foreach \x/\y in {0/0,3/0,0/4} {
  \filldraw[fill=blue!9,draw=blue!58!black,line width=.55pt] (\x,\y) circle[radius=\rad];
  \fill[black] (\x,\y) circle[radius=.10];
 }
 \end{scope}
}
\draw[red!65!black,dashed,line width=.72pt] (6.3,4.2667)--(10.45,-1.2667);
\node[font=\scriptsize] at (1.1,-2.15) {No common line};
\node[font=\scriptsize] at (9.3,-2.15) {Common line};
\end{tikzpicture}
\caption{Three disjoint open disks with centers $(0,0),(3,0),(0,4)$. At left ($r=1.05$), no line meets all three interiors. At right ($r=1.35$), the dashed line $4x+3y=6$ meets all three. At the limiting radius $6/5$, every line misses at least one interior.}\label{fig:disks}
\end{figure}
For example, three collinear balls admit a transversal at every fixed positive separation. Figure~\ref{fig:disks} gives a switch at fixed centers. In the plane, the projection of an open radius-$r$ disk onto any unit normal is an open interval of radius $r$. A common line exists exactly when some directional width of the three centers is less than $2r$. A triangle's minimum width is its least altitude (on each arc of fixed supporting vertices width is a positive cosine with its minimum at an endpoint). The least altitude of the indicated triangle is $12/5$. For $0<r<3/2$ the closures are disjoint on either side of the threshold. The two alternatives apply at fixed radii, including equality.

\section{An exterior Gram representation}\label{sec:gram}
Here $A$ may be any bounded measurable aperture of positive volume. The physical probes $\Omega_i$ are fixed, and the physical occupied band is $-RA$. In the dual gas, $A$ is a fixed detector that observes every internal mode; each occupied pocket $R\Omega_i$, $i\in S$, fills only the ray $u_i$. Let $U_i$ extend $L^2(R\Omega_i)$ by zero and apply the unitary inverse Fourier transform. Set $Z_i=\id_A U_i$ and $X(h)=\sum_{i\in S}u_i\otimes Z_i h_i$. The Gram $X^*X$ has blocks $g_{ij}K_{ij}$ with $g_{ij}=\langle u_i,u_j\rangle$ and $K_{ij}=Z_i^*Z_j$. Dilating to $\Omega_i$ gives the scalar kernel
\[
 (R/2\pi)^d\int_A e^{iRx\cdot(p'-p)}\,dx.
\]
With inverse Fourier phase $e^{ix\cdot p}$, the kernel of $Z_i^*Z_j$ has the difference $p'-p$ shown above. After dilation this is the compression of the projector onto $-RA$. Wick's rule gives determinantal processes on $\bigsqcup_{i\in S}\Omega_i$ in the fixed gas and on $A\times\{1,\ldots,k\}$ in a dual spin basis, with covariances $X^*X$ (after dilation) and $XX^*$, respectively. The void formula~\cite[Theorem 2, Eq.~(1.28)]{sosh} gives the same $H_S$ in both preparations since $\det(I-X^*X)=\det(I-XX^*)$. This holds for every subset, including the triple, at the same phase.

Write $V_i=\id_{A^c}U_i$ and $D_i=I-K_{ii}=V_i^*V_i$. An eigenvector of $X^*X$ with eigenvalue one would give a band-limited vector wave vanishing outside bounded $A$. Fourier uniqueness from an exterior open set and orthogonal pocket supports force every $h_i=0$. Compactness gives strictly positive joint and single deficiencies at fixed $R>0$. Thus $W_i=V_iD_i^{-1/2}$ is isometric. Let $B$ be the Gram of
\[
 (h_i)_i\longmapsto \sum_i u_i\otimes W_i h_i .
\]
The off-diagonal blocks are $-g_{ij}D_i^{-1/2}K_{ij}D_j^{-1/2}$ by $U_i^*U_j=0$ for $i\ne j$. The joint deficiency factors as $D^{1/2}BD^{1/2}$ for $D=\operatorname{diag}(D_i)_{i\in S}$. Since the $Z_i$ are Hilbert--Schmidt, $B-I$ and $D-I$ are trace class, as is $D^{1/2}-I=(D-I)(D^{1/2}+I)^{-1}$. Fredholm determinant multiplicativity gives
\begin{equation}
 \det B=H_S/\prod_{i\in S}H_i,\qquad
 F_S=\Tr\psi(B).\label{eq:psi}
\end{equation}
Here $\psi(t)=t-1-\log t$ is nonnegative on the spectrum, and $\Tr(B-I)=0$ because its diagonal blocks are zero.

For large $R$, two estimates control that trace. With $m$ fixed and $G$ the tag Gram on $S$,
\begin{align}
 B&\ge \max\{e^{-CR},\lambda_{\min}(G)\}I,\qquad B\le mI,\label{eq:floors}\\
 \norm{B-I}_{\HS}^2&\le C R^d.\label{eq:budget}
\end{align}
The Gram floor follows pointwise on exterior fields. The exponential floor is the scalar uncertainty bound applied to each internal component before exterior normalization. Appendix~\ref{app:floor} proves the estimates, including the trace bound after normalization. For $x\in[b,m]$, $0<b\le1$, Taylor expansion at one and splitting at $1/2$ give
\[
 \psi(x)\le C_m(1+\log(1/b))(x-1)^2 .
\]
It follows that $F=O(R^{d+1})$ uniformly in tags. A fixed positive Gram floor gives $F=O(R^d)$.

For two probes the determinant reduces to
\begin{equation}
 F_{ij}=\sum_{n}-\log(1-|g_{ij}|^2 s_n^2),\quad
 s_n=s_n(D_i^{-1/2}K_{ij}D_j^{-1/2}).
 \label{eq:schur}
\end{equation}
This proves exact pairwise phase insensitivity. In \eqref{eq:Gtheta} the pair floor of $1/2$ gives $F_{ij}=O(R^d)$ uniformly.

\section{Where geometry enters the proof}
We now return to the sphere. The shared-mode lemma applies more generally.
\begin{lemma}[Shared exterior modes]\label{lem:common}
Suppose $A$ lies in a supporting half-space with an interior tangent ball at its support point, and a line normal to that plane meets each of a fixed collection of open pockets. There are $\gamma,c>0$ such that, for all sufficiently large $R$, there is a space $E_R$ of dimension at least $cR^d$, a linear map $T:E_R\to L^2(A^c)$ bounded below for each $R$, and linear maps $P_i:E_R\to L^2(R\Omega_i)$ satisfying, for all $v\in E_R$ and all $i$,
\[
 \norm{V_iP_i v-Tv}\le e^{-\gamma R}\norm{Tv}.
\]
\end{lemma}
Appendix~\ref{app:common} constructs the \emph{same} exterior target for all pockets, with exact pocket support and errors relative to the small exterior norm.

Let the tags on a visible subfamily have a unit Gram eigenvector $b$ for eigenvalue $\lambda$. Take $h_i=b_i D_i^{1/2}P_i v$ there and $h_i=0$ elsewhere. With $\varepsilon=e^{-\gamma R}$, the Rayleigh quotient of $B$ is at most
\begin{equation}
 t_R=\frac{(\sqrt\lambda+\sqrt m\,\varepsilon)^2}{(1-\varepsilon)^2}.
 \label{eq:trial}
\end{equation}
Each normalized exterior trial field approximates the same $Tv$, not a separately chosen pairwise mode. The common part therefore has norm $\sqrt\lambda\norm{Tv}$, the errors cost at most $\sqrt m\varepsilon\norm{Tv}$, and $\norm{h}\ge(1-\varepsilon)\norm{Tv}$. Injectivity gives $\dim E_R$ trial dimensions. Since $B-I$ is compact, min--max places at least this many eigenvalues below or at $t_R$ whenever $t_R<1$. For a dependent subfamily $\lambda=0$, so \eqref{eq:psi} gives $F\ge cR^{d+1}$. A spherical aperture supplies a suitable cap for every line direction. This proves the first alternative in Theorem~\ref{th:main}.

For the triad, principal interlacing gives $\lambda\le1/2$ for every phase. For all sufficiently large $R$, $t_R\le 0.6$ and $t_R\le C(\lambda+e^{-2\gamma R})$. The fixed positive value $\psi(0.6)$ controls bounded logarithms, and $-\log t_R-1$ controls growing ones. Summing in \eqref{eq:psi} gives the lower half of \eqref{eq:uniform}, while \eqref{eq:floors}--\eqref{eq:budget} give the upper half. The estimates on $J_3$ follow by subtracting the three volume-order pair costs.

For the converse, take a unit normal $\nu$ and its exterior tangent half-space $T_\nu=\{x:x\cdot\nu>a\}$. Partial Fourier transformation along its boundary preserves the $L^2$ norm on this half-space. At physical transverse frequency $R\zeta$, for almost every $\zeta$, only pockets meeting $\zeta+\R\nu$ in the unscaled pocket coordinates can contribute. If every such family is independent, the minimum positive Gram floor $m_0$ over the finitely many nonempty realized subfamilies is positive. For scalar $f_i=U_i g_i$ this yields
\[
 \int_{T_\nu}\Big|\sum_i u_i f_i\Big|^2
 \ge m_0\sum_i\int_{T_\nu}|f_i|^2 .
\]
Averaging over uniform $\nu$ weights $x$ by $w(x)=\Pr_\nu(x\cdot\nu>a)$. Since $0\le w\le1$ and $w=0$ on $A$, the exterior synthesis energy dominates its $w$-weighted value. For $|x|\ge a+h$, $w\ge c h^{(d-1)/2}$. At $h=R^{-3}$ the collar contains at most $C/R$ of each field's exterior energy $\norm{h_i}^2$, with $g_i=D_i^{-1/2}h_i$ (Appendix~\ref{app:collar}). The resulting lower bound is $c m_0 h^{(d-1)/2}(1-C/R)\sum_i\norm{h_i}^2$. Thus
\[
 B\ge c m_0 R^{-3(d-1)/2} I .
\]
Inserting this polynomial floor in \eqref{eq:psi} and \eqref{eq:budget} proves the second alternative. Without a common line, only proper subfamilies of \eqref{eq:Gtheta} occur. Their Gram floors are at least $1/2$ uniformly in phase, including at $\pi$. This completes Corollary~\ref{cor:triad}.

\paragraph{Two-tag calibration.}
Any two open pockets admit a common line. Applying \eqref{eq:trial} with aligned tags gives $cR^d$ pair eigenvalues $1-s_n$ bounded by $e^{-\gamma R}$, hence $1-s_n^2\le e^{-\gamma'R}$ for a smaller $\gamma'>0$. Put $q=|g_{ij}|^2$ and $L=-\log(1-q)$, taking $L=+\infty$ at $q=1$. For $q<1$, $-\log(1-qx)\le xL$ on $[0,1]$ by convexity. The squared-channel budget and the global ceiling give an upper bound $CR^d\min\{L,R\}$ in \eqref{eq:schur}. Each near-perfect channel costs at least $\min\{L,\gamma'R\}-\log2$. When this minimum is at most $2\log 2$, it equals $L$ for large $R$ and the cost is at least $q/2\ge cL$. Thus, uniformly,
\begin{equation}
 F_{ij}\asymp R^d\min\{R,-\log(1-|g_{ij}|^2)\}.
 \label{eq:two}
\end{equation}
Orthogonal tags factor exactly by \eqref{eq:schur}. All pairs in the triad have $q=1/4$ and remain at volume order.

\section{Interpretation}
Each single cost $-\log H_i$ has order $R^{d+1}$ by comparison with an inscribed and an enclosing ball~\cite{gouraud}. Theorem~\ref{th:main} separates full-scale excess from a relative correction of order at most $R^{-1}\log R$. The triad phase tunes the Gram floor at fixed pair overlaps in magnitude. The leading coefficient and sharp no-line order remain open. Scalar pair costs are full-scale and can cancel the positive contributions in \eqref{eq:psi}, leaving the scalar irreducible triple cost open.

\appendix
\clearpage\onecolumn
\section{The uncertainty floor and the trace budget}\label{app:floor}
Enclose $A$ in a slab of fixed width, and enclose the frequency union in a slab of width $CR$ in the same direction. In one dimension the top concentration eigenvalue of a spatial interval and a frequency interval of time--bandwidth product proportional to $R$ has defect at least $e^{-C'R}$ for large $R$~\cite{fuchs}. Slice a band-limited function in transverse physical coordinates and apply this inequality in the normal coordinate. Mass outside the spatial slab is exterior mass for $A$. Thus each scalar component supported in the bounded frequency union satisfies
\begin{equation}
 \norm{\id_{A^c} f}^2\ge e^{-C'R}\norm{f}^2.\label{eq:unc}
\end{equation}
In particular all single deficiencies have this floor. For $g_i=D_i^{-1/2}h_i$, orthogonality of the full-space frequency supports gives $\norm{\sum_i u_i\otimes U_i g_i}^2=\sum_i\norm{g_i}^2\ge\sum_i\norm{h_i}^2$. Apply \eqref{eq:unc} to each internal component. Pointwise in the exterior, the Gram matrix also bounds the synthesis norm below by $\lambda_{\min}(G)\sum_i|V_i g_i|^2$. Integrating gives \eqref{eq:floors}. The upper bound uses $\norm{W_i}=1$ and Cauchy--Schwarz.

For a scalar pair let $L=D_i^{-1/2}K_{ij}D_j^{-1/2}$. The scalar joint normalized deficiency has positive diagonal identity blocks and off-diagonal blocks $-L,-L^*$, so $LL^*\le I$. The unnormalized aperture Gram $K=(K_{st})_{s,t\in\{i,j\}}$ satisfies $0\le K\le I$. Its $jj$ block in $K^2\le K$ gives $K_{ji}K_{ij}\le K_{jj}D_j$. Hence $\Delta=K_{ij}D_j^{-1}K_{ji}$ has $\Tr\Delta\le\Tr K_{jj}$. On the spectral subspace $K_{ii}\le 1/2$, the partial trace of $LL^*$ is bounded by $2\Tr\Delta$. The complementary subspace has dimension at most $2\Tr K_{ii}$ and $LL^*\le I$. Consequently
\[
 \Tr LL^*\le 2(\Tr K_{ii}+\Tr K_{jj}),\qquad
 \Tr K_{ii}=(R/2\pi)^d |A|\,|\Omega_i|.
\]
Multiplication by $|g_{ij}|\le1$ can only decrease this budget. Summing over the finitely many ordered pairs yields \eqref{eq:budget}. This argument controls the normalized cross operators despite the exponentially small floors of the individual deficiencies.

\section{Proof of the shared exterior mode lemma}\label{app:common}
We give the details because the determinant lower bound requires exponential \emph{relative} precision on a space of volume-order dimension. Use coordinates $x=(y,s)\in\R^{d-1}\times\R$ with the line direction as normal and remove its common transverse momentum by modulation. Each open pocket contains a box $(-\Delta,\Delta)^{d-1}\times[p_i-\Delta,p_i+\Delta]$ for a common fixed $\Delta>0$. For a sufficiently small fixed $w>0$ translate the normal origin so that $A\subset\{s\le\eta\}$ and $(-w,w)^{d-1}\times[-S,0]\subset A$ up to boundaries. Here $S>0$ is fixed and $0\le\eta\le Cw^2$. For a tangent ball of radius $r$, take $S=r/2$ and choose the support-plane offset to accommodate the cap height $r-\sqrt{r^2-|y|^2}$.

\paragraph{Transverse concentration.}
The exponential pre-plunge bound of Bonami et al.~\cite[Theorem 3.2, Eq.~(3.4)]{bonami} supplies a transverse space $U_R$ with Fourier support in $R(-\Delta,\Delta)^{d-1}$, dimension at least $c(wR)^{d-1}$ and leakage norm at most $C e^{-c_0wR}$ outside $(-w,w)^{d-1}$. For clarity, in one dimension take bandwidth parameter $c_*=2w\Delta R/\pi$. A fixed small multiple of $c_*$ eigenfunctions has squared leakage bounded by $e^{-c'c_*}$ because, up to a bounded prefactor, the leakage bound $(\pi c_*)^n e^{-\pi c_*/2}/n!$ at $n=\lfloor c_*/10\rfloor$ has negative exponential rate by Stirling's formula. Order the eigenvalues and use Fourier duality to take the band-limited realizations. Tensorizing the coordinate spans preserves the exponential estimate for every unit vector. The constants are independent of sufficiently small $w$ for fixed $\Delta$ and $d$. Kulikov~\cite[Theorem 1.4]{kulikov} extends exponential control nearer the plunge.

\paragraph{A target on the exterior.}
Set $b=w^{2/3}$, $\rho=w^{7/6}$, $N=\lfloor\rho R\rfloor$ and $n=\lfloor\delta R\rfloor$, with $\delta>0$ chosen after $w$. Take Laguerre polynomials $L_j$ orthonormal for $e^{-z}\,dz$ on $[0,\infty)$ and $Q(z)=\sum_{j=0}^n c_jL_j(z)$, $\sum|c_j|^2=1$. The normal target on $s\ge0$ is
\[
 h_Q(s)=e^{-R(s+b)^2/2}\,Q(2bR(s-\eta)).
\]
Tensor this map with $U_R$, set it to zero on $s<0$, and restrict to $A^c$ to obtain $T$ on $E_R=U_R\otimes\C^{n+1}$. Above $s=\eta$ all transverse positions are exterior. The three-term Laguerre recurrence gives $\norm{zQ}_{L^2(e^{-z})}\le4(n+1)$, so at least $3/4$ of the weighted mass lies in $z\le8(n+1)$. With $z=2bR(s-\eta)$ this proves
\begin{equation}
 \norm{Tv}\ge c(2bR)^{-1/2}e^{-Rb^2/2-RH_R}\norm v,\qquad
 H_R=b\eta+\tfrac12\left(\eta+\frac{4(n+1)}{bR}\right)^2 .
 \label{eq:target}
\end{equation}
The tensor bound follows by orthonormal expansion in $U_R$. In particular, the target map is injective and bounded below at each fixed $R$.

\paragraph{Matching the modulations on one half-line.}
Write $t=2bRs$, $Y=2bR\eta$, $\sigma_i=p_i/(2b)$. Project $e^{-i\sigma_i t}Q(t-Y)$ in $L^2(e^{-t}dt)$ onto polynomials of degree at most $N$, and denote the polynomial by $Q_i(t)$. The ordinary Laguerre generating function $(1-z)^{-1}\exp[-tz/(1-z)]$ shows that translation by $Y$ acts on coefficients through the series $\exp[Yz/(1-z)]$. Cauchy's estimate on $|z|=1/2$ therefore bounds its norm on degree $n$ by a polynomial in $R$ times $\exp(Y+n\log2)$. If $a_{lj}$ is the $L_l$ coefficient of $e^{-i\sigma_i t} L_j(t)$, integration of the two generating functions yields
\begin{equation}
 \sum_{l,j\ge0}a_{lj}z^l v^j
 =\big[1-zv+i\sigma_i(1-z)(1-v)\big]^{-1}.\label{eq:lag}
\end{equation}
On $|z|\le1+c_1 b^2$ and $v=0$, the denominator modulus is at least $\sqrt{1+\sigma_i^2}-|\sigma_i|(1+c_1 b^2)\ge c b$. Choose $c_1$ for the largest fixed $|p_i|$, then choose $c_2$ small enough that $|v|\le c_2 b^2$ leaves a lower bound of order $b$, since the perturbation is $O(|v|/b)$. The coefficient bound is consequently $(C/b)(1+c_1 b^2)^{-l}(c_2 b^2)^{-j}$. Sum the geometric squared tail over $l>N$, use the translation estimate and Cauchy--Schwarz over $j\le n$. The weighted projection error is bounded by a polynomial in $R$ (at fixed $w$) times
\begin{equation}
 \exp\{R[-c_3\rho b^2+2b\eta+C\delta(1+|\log b|)]\}.\label{eq:lagtail}
\end{equation}
Multiplying the approximation by $e^{iRp_i s}e^{-R(s+b)^2/2}$ on $s\ge0$ gives the common target with an additional norm factor at most $(2bR)^{-1/2}e^{-Rb^2/2}$. Indeed the squared Gaussian contributes $e^{-Rb^2}e^{-t}e^{-Rs^2}$. In \eqref{eq:lagtail}, $\rho b^2=w^{5/2}$ dominates $b\eta=O(w^{8/3})$ and $\eta^2=O(w^4)$. Choose $w$ sufficiently small and then $\delta$ sufficiently small, so that the positive exponent terms and $H_R$ cost less than half the negative rate for all large $R$. Relative to \eqref{eq:target} the error is exponentially small.

\paragraph{Fourier cropping and the remaining exterior.}
Continue the packet $g_i(s)=e^{iRp_i s}e^{-R(s+b)^2/2}Q_i(2bRs)$ analytically to the full line. Its projected coefficient norm is at most the translation bound because modulation is unitary. Cauchy's bound on the Laguerre generating function at radius $w$ gives, for $j\le N$,
\[
 |L_j(2bRs)|\le (1-w)^{-1}\exp\!\left[\rho R\log(1/w)+\frac{2bw}{1-w}R|s|\right].
\]
For the Fourier offset $k$ from $Rp_i$ we will move the contour to $\operatorname{Im}s=-\operatorname{sgn}(k)\Delta$. On the real or shifted line, $|s|\le|\operatorname{Re}s+b|+b+\Delta$. Sum with the coefficient bound and complete the Gaussian square. The real-line norm is at most a polynomial times $e^{RB_w}$, where one can take
\[
 B_w\le C[\rho\log(1/w)+b\eta+\delta+bw(1+b+\Delta)+(bw)^2]=o(w)
\]
with $\delta\le w^2$. On $s<-S$ retain half the Gaussian decay to gain a further $e^{-c_SR}$. On the shifted contour the Gaussian pays $e^{R\Delta^2/2}$, the modulation-removed Fourier phase gains $e^{-\Delta|k|}$, and the same envelope bounds the integral up to powers of $R$. Integrating $|k|\ge R\Delta$ gives a discarded $L^2$ norm at most a polynomial times $e^{-R\Delta^2/2+RB_w}$. Clip to the allowed normal interval. With the tangential factor this is an \emph{exactly} pocket-supported Fourier amplitude $P_i v$.

For $s<0$ outside $A$, either $s<-S$ or $y$ lies outside the transverse cube. Before cropping, the contribution is bounded by a polynomial times $e^{RB_w}(e^{-c_SR}+e^{-c_0wR})$. The crop error bounds hold in full space. Since $b^2=w^{4/3}=o(w)$ and $H_R=o(w)$ for the ordered choices above, all these errors are exponentially smaller than \eqref{eq:target}. All bounds are operator norms on coefficient space tensored with the transverse identity or concentration operator, so they hold for arbitrary superpositions. Finally $(n+1)\dim U_R\ge cR^d$ after fixing $w,\delta$. This proves Lemma~\ref{lem:common}. The positive lower bound requires slack inside each pocket. Its constants can deteriorate as a transversal approaches grazing or a fixed separation is increased.

\section{Mass in the thin exterior collar}\label{app:collar}
Let $f$ have frequencies in $B_{PR}(0)$ for fixed $P$ and normalize $\norm{\id_{A^c} f}=1$. From \eqref{eq:unc}, $\norm f\le e^{C_0R}$. For each unit $\omega$, expand the radial function $f((a+t)\omega)$ on $0\le t\le1$ by replacing $e^{it\xi\cdot\omega}$ in its Fourier integral with its Taylor polynomial of degree $N=\lfloor KR\rfloor$. The remainder of the real-parameter exponential has modulus at most $(PR)^{N+1}/(N+1)!$. The Fourier $L^1$ norm is at most $C R^{d/2}\norm f$. By Stirling, $K$ can be fixed sufficiently large that the error is at most $e^{-2R}$ uniformly in $\omega$ and $t$.

The shifted orthonormal Legendre basis has sums of squared pointwise values at most $\sum_{j=0}^N(2j+1)=(N+1)^2$. Thus $\norm{p}_\infty\le(N+1)\norm{p}_{L^2(0,1)}$ and the $L^2$ mass of any degree-$N$ polynomial on $[0,h]$ is at most $h(N+1)^2$ times its total mass. Apply this with the uniform approximation, integrate in $\omega$, and bound the radial Jacobian above and below on $a\le r\le a+1$. The exterior normalization gives
\begin{equation}
 \norm{\id_{\{a<|x|<a+h\}}f}^2
 \le C h(N+1)^2(1+e^{-4R}).
\end{equation}
Take $h=R^{-3}$ and restore the normalization to obtain the stated $O(R^{-1})$ fraction. For $|x|\ge a+h$, the cap of normals with $x\cdot\nu>a$ has angular radius $\arccos(a/|x|)\ge c\sqrt h$ and hence normalized measure at least $c' h^{(d-1)/2}$. These estimates justify the half-space averaging step. The logarithm in the resulting action bound comes from the polynomial spectral floor. Its presence in the true asymptotic remains open.

\section{Scope of the formal evidence}\label{app:scope}
The historical Lean replay covered 113 modules (59 verification and 54 extension). An initial local run on DRE16 added 12 finite-radius modules. A later zero-reuse cold build checked those 125 and 20 further modules, for 145 in total, under Lean 4.35.0-rc4. The table lists selected checked statements, not all steps in the analytic proof.

For bounded pockets, finite aperture volume and finite $R\ge0$, the first local additions prove equality of the two preparations' integrated determinantal coefficients at the same phase for every subset of the explicit triad, including the full triple. Given probability count laws with integrable binomial moments matching those coefficients at every order, Lean derives the zero-count series and same-phase hole equality between preparations on every subset. For proper subsets it also gives invariance across phases. The disjoint probes' count laws and moment identities come from determinantal-process theory.

The 20 further modules give the near-singular triad spectrum and the uniform one-half floor on proper subfamilies. They verify the weighted Laguerre packet projection error and the normalized trial-space bound given the common target, block isometries and relative approximation. They also establish the tangent half-space inequality for iterated Fourier fields under the slice support and integrability hypotheses, and the physical scalar $R^{-3}$ collar bound under the strip uncertainty estimate. The common-mode construction and Fourier identification, spherical averaging, Fredholm and spectral-counting steps, and the full large-$R$ rates use the analytic arguments.

\setlength{\intextsep}{6pt plus 2pt minus 2pt}
\begin{table}[htb]
\centering\small
\caption{Historical Lean scope for the mechanisms used here. The two lanes also cover results outside this manuscript.}\label{tab:scope}
\begin{tabularx}{\textwidth}{@{}p{.19\textwidth}X@{}}\toprule
Topic & Selected historical statements\\\midrule
Normalization and cost & Finite pair Schur determinant and spectral log-cost bound from a floor and squared deviations.\\
Three directions & Complex Gram determinant and endpoint spectra, finite tag examples, conditional trial-energy bound and a real-fiber missing-tag guard.\\
Open-disk geometry & Exact planar disk projection test and strict $r>6/5$ threshold for the $3$--$4$ right triangle, with perturbation bounds.\\
Extension estimates & Finite cyclic gauges and conditional Rayleigh estimates. The conditional floor estimate takes a collar budget and tangent-cap bounds as inputs.\\\bottomrule
\end{tabularx}
\end{table}

\paragraph{Computational evidence and authorship.}
Mark Gladden directs the research program, defines its objectives, selects the findings for development and is responsible for approval and release. AI systems contributed substantively to the mathematics, computations, Lean formalization, source review, internal criticism and drafting. Internal checks are not independent human peer review. Appendix~\ref{app:scope} specifies the Lean coverage.

\begingroup\footnotesize\setlength{\bibsep}{0pt}

\par\medskip
\noindent\textbf{Later formal verification.} The Palomar registration and merged Lean Pool contribution for Original v0.4 Pass B2 cover both directional-rank cases of Theorem~1 and four results of Corollary~2 for the spherical marked-pocket model: proper-mask invariance, uniform common-line crossover, signed endpoint contrast and the no-common-line ceiling. \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-06-000064&version=1}{Palomar PALOMAR-2026-12-06-000064 v1}, \href{https://github.com/LeanPool/lean-pool/pull/1213}{Lean Pool \#1213}.

\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{12}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Gouraud et~al.(2022)Gouraud, {Le Doussal}, and Schehr]{gouraud}
Gabriel Gouraud, Pierre {Le Doussal}, and Gr{\'e}gory Schehr.
\newblock Hole probability for noninteracting fermions in a $d$-dimensional
  trap.
\newblock \emph{EPL}, 137, 2022.
\newblock \doi{10.1209/0295-5075/ac4aca}.
\newblock URL \url{https://arxiv.org/abs/2104.08574v1}.

\bibitem[Widom(1995)]{widom}
Harold Widom.
\newblock Asymptotics for the {Fredholm} determinant of the sine kernel on a
  union of intervals.
\newblock \emph{Communications in Mathematical Physics}, 171:\penalty0
  159--180, 1995.
\newblock \doi{10.1007/BF02103774}.
\newblock URL \url{https://arxiv.org/abs/hep-th/9405010v1}.

\bibitem[Fahs and Krasovsky(2024)]{fahs}
Benjamin Fahs and Igor Krasovsky.
\newblock Sine-kernel determinant on two large intervals.
\newblock \emph{Communications on Pure and Applied Mathematics}, 77:\penalty0
  1958--2029, 2024.
\newblock \doi{10.1002/cpa.22147}.
\newblock URL \url{https://arxiv.org/abs/2003.08136v1}.

\bibitem[Menssen et~al.(2017)Menssen, Jones, Metcalf, Tichy, Barz, Kolthammer,
  and Walmsley]{menssen}
Adrian~J. Menssen, Alex~E. Jones, Benjamin~J. Metcalf, Malte~C. Tichy, Stefanie
  Barz, W.~Steven Kolthammer, and Ian~A. Walmsley.
\newblock Distinguishability and many-particle interference.
\newblock \emph{Physical Review Letters}, 118:\penalty0 153603, 2017.
\newblock \doi{10.1103/PhysRevLett.118.153603}.
\newblock URL \url{https://arxiv.org/abs/1609.09804v1}.

\bibitem[Shchesnovich and Bezerra(2018)]{shches}
V.~S. Shchesnovich and M.~E.~O. Bezerra.
\newblock Collective phases of identical particles interfering on linear
  multiports.
\newblock \emph{Physical Review A}, 98:\penalty0 033805, 2018.
\newblock \doi{10.1103/PhysRevA.98.033805}.
\newblock URL \url{https://arxiv.org/abs/1707.03893v3}.

\bibitem[Paul(2024)]{paul}
Nisarga Paul.
\newblock Area-law entanglement from quantum geometry.
\newblock \emph{Physical Review B}, 109:\penalty0 085146, 2024.
\newblock \doi{10.1103/PhysRevB.109.085146}.
\newblock URL \url{https://arxiv.org/abs/2210.13502v1}.

\bibitem[Swingle(2012)]{swingle}
Brian Swingle.
\newblock R{\'e}nyi entropy, mutual information, and fluctuation properties of
  {Fermi} liquids.
\newblock \emph{Physical Review B}, 86, 2012.
\newblock URL \url{https://arxiv.org/abs/1007.4825}.

\bibitem[{Del Vecchio Del Vecchio} et~al.(2026){Del Vecchio Del Vecchio}, {Le
  Doussal}, and Schehr]{thermal}
Giuseppe {Del Vecchio Del Vecchio}, Pierre {Le Doussal}, and Gr{\'e}gory
  Schehr.
\newblock A transition in the hole probability at finite temperature for free
  fermions in $d$ dimensions.
\newblock arXiv:2605.05431v1, 2026.
\newblock URL \url{https://arxiv.org/abs/2605.05431v1}.

\bibitem[Soshnikov(2000)]{sosh}
Alexander Soshnikov.
\newblock Determinantal random point fields.
\newblock \emph{Russian Mathematical Surveys}, 55:\penalty0 923--975, 2000.
\newblock \doi{10.1070/RM2000v055n05ABEH000321}.
\newblock URL \url{https://arxiv.org/abs/math/0002099v4}.

\bibitem[Fuchs(1964)]{fuchs}
W.~H.~J. Fuchs.
\newblock On the eigenvalues of an integral equation arising in the theory of
  band-limited signals.
\newblock \emph{Journal of Mathematical Analysis and Applications}, 9:\penalty0
  317--330, 1964.

\bibitem[Bonami et~al.(2021)Bonami, Jaming, and Karoui]{bonami}
Aline Bonami, Philippe Jaming, and Abderrazek Karoui.
\newblock Non-asymptotic behavior of the spectrum of the sinc-kernel operator
  and related applications.
\newblock \emph{Journal of Mathematical Physics}, 62:\penalty0 033511, 2021.
\newblock \doi{10.1063/1.5140496}.
\newblock URL \url{https://arxiv.org/abs/1804.01257v1}.

\bibitem[Kulikov(2024)]{kulikov}
Aleksei Kulikov.
\newblock Exponential lower bound for the eigenvalues of the time-frequency
  localization operator before the plunge region.
\newblock \emph{Applied and Computational Harmonic Analysis}, 71:\penalty0
  101639, 2024.
\newblock \doi{10.1016/j.acha.2024.101639}.
\newblock URL \url{https://arxiv.org/abs/2306.12430v1}.

\end{thebibliography}
\endgroup
\end{document}